\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=23pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{libertinus}
\usepackage{microtype,booktabs,tabularx,enumitem,xcolor,fancyhdr,titlesec,needspace,csquotes,tikz,caption}
\usepackage[backend=biber,style=numeric-comp,sorting=nyt,maxbibnames=8,giveninits=true,
  doi=true,url=true,eprint=true,urldate=long,isbn=false]{biblatex}
\usepackage{xurl,hyperref,bookmark}
\definecolor{rust}{HTML}{A34426}
\definecolor{ink}{HTML}{15374D}
\definecolor{teal}{HTML}{006660}
\definecolor{slate}{HTML}{456072}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
 pdfauthor={Jorge González de Gracia},pdftitle={Four-copy Werner bounds for nine-label qutrit codes},
 pdfsubject={Bell II. Coherent filtering and a sharp Schmidt-rank threshold},
 pdfkeywords={Werner states, partial transpose, local filtering, distillability, Lean 4}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\renewcommand{\headrule}{\hbox to\headwidth{\color{slate}\leaders\hrule height .35pt\hfill}}
\fancypagestyle{first}{\fancyhead{}\renewcommand{\headrule}{}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titleformat{\subsubsection}[runin]{\bfseries\color{ink}}{\thesubsubsection}{.6em}{}[.]
\titlespacing*{\section}{0pt}{2.0ex plus .6ex minus .3ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.55ex plus .5ex minus .3ex}{.6ex}
\newtheoremstyle{result}{6pt}{5pt}{\itshape}{}{\color{ink}\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=0pt,leftmargin=1.7em}
\allowdisplaybreaks[1]
\AtBeginBibliography{\raggedright}
\renewbibmacro{in:}{}
\AtEveryBibitem{%
  \clearfield{urlyear}\clearfield{urlmonth}\clearfield{urlday}%
  \ifentrytype{article}{\clearfield{url}\clearfield{eprint}}{}%
  \iffieldundef{eprint}{}{\clearfield{url}}%
  \iffieldundef{doi}{}{\ifboolexpr{test {\iffieldequalstr{entrykey}{TomarCopies}} or test {\iffieldequalstr{entrykey}{TomarEndpoint}}}{}{\clearfield{url}}}}
\DeclareFieldFormat{url}{\href{#1}{\textsf{View source}}}
\DeclareFieldFormat{doi}{\href{https://doi.org/#1}{\textsf{doi\addcolon\thinspace #1}}}
\DeclareFieldFormat{title}{\mkbibemph{#1}}
\DeclareFieldFormat[article]{title}{#1}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathcal D}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ttf}[1]{\texttt{\small #1}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\bra{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\cL}{\mathcal L}

\newcommand{\el}{\ell}
\newcommand{\Trps}{\mathsf T}

\newcommand{\uno}{\mathbf 1}

\newcommand{\HH}{\mathcal H}

\begin{document}
\thispagestyle{first}
\pdfbookmark[1]{Abstract}{abstract}
{\noindent\sffamily\small\bfseries\color{teal}BELL II\enspace / \enspace QUANTUM INFORMATION\hfill 21 DECEMBER 2026\par}
\vspace{7pt}
{\raggedright\color{ink}\fontsize{25}{28}\selectfont\bfseries
 Four-copy Werner bounds for\\nine-label qutrit codes\par}
\vspace{6pt}
{\noindent\sffamily\large\color{teal}Coherent filtering and a sharp Schmidt-rank threshold\par}
\vspace{6pt}
{\noindent\large\bfseries Jorge González de Gracia\quad\normalfont\color{slate}\sffamily Independent Researcher\par}
\vspace{8pt}{\color{teal}\hrule height .85pt}\vspace{8pt}
\noindent\textbf{Abstract.}
A collective projection on Alice's share of four qutrit Werner pairs can preserve a
negative partial transpose while excluding all negative tests of Schmidt rank at most
two. We prove a uniform bound for a family of rank-nine orthogonal projections. Each code generator pairs a two-qutrit
prefix with a distinct computational label. The prefixes form an orthonormal basis
and have largest squared Schmidt coefficient at most \(1/2\). Bob is unrestricted.
An exact positive matrix identity bounds the four-copy Werner form by both a spectral
margin and the mass outside the three most populated labels. We classify equality for
each fixed basis. In a code with largest prefix probability \(4/9\), a rank-three
witness detects negativity throughout \(99/200\le t\le1/2\). The conditional state
has local dimensions \(9\) and \(81\) and is one-copy undistillable on this interval.
The bound, necessary conditions for equality and parameter interval are formalized
in Lean~4. The full classification and the filter application are analytic results,
with exact arithmetic checks for the examples.
\par
\section{The four-copy question}\label{sec:introduction}

A negative eigenvalue of a partially transposed state is evidence of entanglement.
To distill entanglement from one copy, the negative expectation must already occur
on a vector of Schmidt rank at most two~\cite{DiVincenzo2000,Dur2000}. Can a local measurement preserve a negative eigenvalue while making
every such rank-two test strictly positive? We study a measurement on four qutrit pairs which retains a nine-dimensional subspace on
Alice's side. Its outcome preserves superpositions of nine distinguishable
labels. Bob keeps all four qutrits.

For a pair of qutrits let \(\mathsf F\) exchange the parties, and write
\[
  \rho_t=\frac{I-t\mathsf F}{9-3t},\qquad
  \rho_t^{\Gamma_B}=\frac{I-t\proj{\Omega}}{9-3t},\qquad
  \ket{\Omega}=\sum_{x=0}^2\ket{xx}.
\]
We use \(0\le t\le1\) for the physical state. The partial transpose has a negative eigenvalue
for \(t>1/3\), since \(\norm{\Omega}^2=3\). A unit vector of Schmidt rank at
most two has squared overlap at most two with \(\Omega\), with equality for
\((\ket{00}+\ket{11})/\sqrt2\). Thus \(t=1/2\) is the one-pair endpoint.
Four pairs permit collective tests entangled across copies within each laboratory.

\subsection{The form and the code}

Put \(\dd=\{0,1,2\}\), \([4]=\{1,2,3,4\}\) and
\(\HH=(\C^3)^{\otimes4}\). Identify \(C\in\operatorname{End}(\HH)\)
with \(\ket C=\sum_{x,y\in\dd^4}C_{xy}\ket x_A\ket y_B\).
Its Schmidt rank across the laboratories is \(\rank C\), and
\(N=\norm C_F^2=\langle C\mid C\rangle\). Contracting
\(\bra\Omega\) at the pairs in \(S\) gives the coefficient matrix
\(\Tr_S C\) of the remaining vector. Expansion of the four factors therefore
gives the partial trace form \cite{CostaRico2025,Qi2024}
\begin{equation}\label{eq:form}
 q_{\boldsymbol t}(C)=
 \sum_{S\subseteq[4]}\left(\prod_{j\in S}(-t_j)\right)\norm{\Tr_S C}_F^2,\qquad
 q_4(C)=q_{(1/2,1/2,1/2,1/2)}(C).
\end{equation}
We write \(q_t(C)\) for equal physical parameters \(t\), reserving \(q_4\)
for the four-copy endpoint. The empty trace gives \(C\), and the full trace
gives \(\tr C\). Throughout, the inner product is conjugate linear in its
first argument.

The first two sites on Alice's side form the \emph{prefix}. The last two,
or \emph{suffix}, carry a label \(i=(a,b)\in\dd^2\).
An admissible family consists of nine complex \(3\times3\) matrices satisfying
\begin{equation}\label{eq:code}
 \tr(M_i^*M_j)=\delta_{ij},\qquad
 p=\max_i\norm{M_i}_{\op}^2\le\tfrac12,\qquad
 \mathcal S=\spn\{\ket{M_i}\otimes\ket i:i\in\dd^2\},
\end{equation}
where \(\ket{M_i}=\sum_{x,y}(M_i)_{xy}\ket{xy}\).
The operator norm bound limits the largest Schmidt probability of each
prefix. Orthogonality of the prefixes is a separate hypothesis, stronger
than orthogonality of the nine code generators. We call this family of
subspaces the Bell II codes. No error-correction property is assumed.

Let \(P_i=I_9\otimes\proj i\), \(r_i=\norm{P_i C}_F^2\), and sort
the nine masses as \(r_{(1)}\ge\cdots\ge r_{(9)}\). They sum to \(N\).
A label is active when \(r_i>0\).

\begin{theorem}[Bell II]\label{thm:main}
For every admissible family and every \(C\in\operatorname{End}(\HH)\)
with \(\rank C\le2\) and \(\im C\subseteq\mathcal S\),
\begin{equation}\label{eq:margin}
 q_4(C)\ \ge\
 \max\left\{\frac{(1-2p)(6p-1)}{192}\,N,\;
              \frac{1}{768}\sum_{j=4}^9 r_{(j)}\right\}\ \ge\ 0 .
\end{equation}
There is no further restriction on the \(81\) columns of \(C\).
\end{theorem}

Since \(1/3\le p\le1/2\), a nonzero test is strictly positive whenever
\(p<1/2\) or at least four labels are active. Equality can occur with two
or three labels. In fact every endpoint zero annihilates the entire code
(Corollary~\ref{cor:annihilate}). For rank one the optimal uniform bound
is \(N/8\) (Proposition~\ref{prop:rank-one}).
Theorem~\ref{thm:cube} extends the sign to independent parameters
\(0\le t_j\le1/2\). No restriction is imposed on the range of \(C^*\).
In the equality case \(q_4(C)=0\), however, this range is necessarily
orthogonal to the entire code.

\subsection{Relation to other Werner bounds}

The unrestricted inequality at two copies is treated in
\cite{FuGaoPark2026,SongChen2026,Fraser2026,Bharti2026}.
For three copies see \cite{TomarCopies,Duic2026}.
Tomar \cite[Theorems 1.1--1.4 and Proposition 8.1]{TomarCopies}
gives a four-qutrit result without a range constraint up to \(t=4979/10000\).
At \(t=1/2\), relevant sufficient conditions include a common plane for
\(\im C\) and \(\im C^*\), special one-excitation subspaces and a local
support reduction \cite[Theorems 4.7 and 8.1, Lemma 6.1]{TomarEndpoint}.
The canonical Bell--Weyl code also falls under the two-check stabilizer
result of Dexter and GPT 6.2 Astra \cite{DexterCodes}. Quantitative bounds
for other particular codes appear in \cite{MSCompressions,MSCyclic}.
Section~\ref{sec:examples} identifies the overlap and gives explicit tests
outside several of these hypotheses.

Our proof uses an isometry and three replicas. The extra constraint is
obtained by conditioning one replica on its label. This separates its
prefix from the auxiliary two-dimensional system and permits a positive
reduction involving \(I-2M_iM_i^*\). A single rational identity treats all
sixteen traces. A second choice of multipliers measures the cost of leaving
the equality configurations. Sections~\ref{sec:method} and~\ref{sec:margin}
prove Theorem~\ref{thm:main} without using an endpoint inequality for fewer
copies. The analytic classification in Section~\ref{sec:zeros} uses
the prior polynomial argument for two-dimensional local supports
\cite{MSSupports}. Section~\ref{sec:verification} specifies the scope of
the formal proofs.

Our application concerns one successful block of four pairs.
It leaves the unfiltered four-copy endpoint and distillation from multiple
successful blocks undecided. Results on all-copy undistillability for other
parameter regimes \cite{Faisal2026,LuNPT} address a different question.

\section{A coherent filter and a rank-three witness}\label{sec:filter}

\subsection{What the measurement keeps}

Let \(P=P_{\mathcal S}\) be the orthogonal projection onto the code. Alice
performs the two-outcome projective measurement \(\{P,I-P\}\) on her four
qutrits and announces success for \(P\). Her reduced state before the measurement
is \(I_{81}/81\). Thus every admissible code gives the same success probability,
\(\tr(P)/81=1/9\). The conditional state on \(\mathcal S\otimes\HH\) is
\begin{equation}\label{eq:filter}
  \sigma_t=9(P\otimes I)\rho_t^{\otimes4}(P\otimes I).
\end{equation}
There is a direct implementation on Alice's side. For each label \(i\) choose a
unitary \(U_i^{\mathrm{dec}}\) on the prefix sending \(\ket{M_i}\) to
\(\ket{00}\). Apply \(\sum_i U_i^{\mathrm{dec}}\otimes\proj i\), test
the prefix for \(00\), and retain the two label qutrits on success.
The resulting map \(K=\sum_i\ket i\bra{M_i,i}\) satisfies
\(K^*K=P\) and \(KK^*=I_9\). It identifies the accepted subspace
isometrically with the two output qutrits. Bob's laboratory is unchanged.

Only the success bit is measured. Resolving the nine rank-one outcomes inside
\(P\) and discarding the label would give a mixture of product states,
since Alice would then be in a fixed pure state for each outcome.

Partial transposition on Bob's side commutes with the filter. For any
\(C\ne0\) with \(\im C\subseteq\mathcal S\), equations~\eqref{eq:form}
and~\eqref{eq:filter} give
\begin{equation}\label{eq:expectation}
 \frac{\langle C\vert\sigma_t^{\Gamma_B}\vert C\rangle}{\langle C\mid C\rangle}
     =\frac{9q_t(C)}{(9-3t)^4 N}.
\end{equation}
This covers every test in the output space. Equivalently, on the ambient space
the projection replaces \(C\) by \(PC\), which cannot increase its rank.
Theorem~\ref{thm:cube} and the one-copy distillation criterion
\cite{DiVincenzo2000,Dur2000} therefore exclude one-copy distillation of
\(\sigma_t\) for \(0\le t\le1/2\). The remaining issue is whether the partial
transpose can have a negative direction of larger rank.

\subsection{An interior code}

Take all indices modulo three. Let \(X\ket j=\ket{j+1}\) and put
\begin{equation}\label{eq:interior}
 D_b=2I-3\proj b,\qquad
 f(a,b)=\begin{cases}-a&b=0,\\ a&b=1,2,\end{cases}
 \qquad F_{ab}=D_bX^{f(a,b)},\qquad M_{ab}=F_{ab}/3 .
\end{equation}
Distinct shifts have disjoint support. At fixed shift the inner products
are \(\tr(D_bD_c)=9\delta_{bc}\), and \(b\) and the shift determine \(a\).
Each normalized prefix has Schmidt probabilities \((4/9,4/9,1/9)\).
Thus \(p=4/9\) and \eqref{eq:margin} gives \(q_4(C)\ge5N/5184\)
for every rank-at-most-two test in this code.

\begin{theorem}[Schmidt-rank threshold for the filtered state]\label{thm:filter}
For the code~\eqref{eq:interior} and every \(99/200\le t\le1/2\),
\(\sigma_t\) has negative partial transpose (NPT) and is one-copy
undistillable. The smallest Schmidt rank of a vector with strictly negative
expectation against \(\sigma_t^{\Gamma_B}\) is three.
\end{theorem}
\begin{proof}
Set \(E=\operatorname{diag}(1,-1,-2)\). With the prefix matrices
\(U_i=D_iX^i\), \(V_i=X^{i-1}E\), define
\begin{equation}\label{eq:witness}
 A_i=\ket{U_i}\bra{V_i},\qquad
 R=\sum_{i=0}^2 A_i\otimes\proj{ii}.
\end{equation}
Since \(f(i,i)=i\), the range of \(R\) lies in the code. Its three terms
have mutually orthogonal left vectors and mutually orthogonal right vectors
by their labels. Hence \(\rank R=3\) and \(\norm R_F^2=3\cdot9\cdot6=162\).

The trace of each \(A_i\) vanishes by the shift difference. The matrices are
real, and their two partial traces are
\[
  U_i^{\Trps}V_i=D_0X^{-1}E,\qquad
  U_iV_i^{\Trps}=X^i\operatorname{diag}(-1,-2,-4)X^{1-i}.
\]
Both have squared Frobenius norm \(21\). For \(i\ne j\) the corresponding
inner products are \(21\) and \(14\), the latter from cyclically shifting
the three diagonal entries. The \(A_i\) themselves are orthogonal with
squared norm \(54\). Thus the prefix form has diagonal \(54-42t\)
and off-diagonal entries \(-35t\). The suffix contributes \((1-t)^2\)
on the diagonal and \(t^2\) off the diagonal, because two different
suffixes agree only after both sites have been traced. Consequently
\begin{align}
 q_t(R)&=3(1-t)^2(54-42t)-210t^3 \notag\\
       &=162-450t+414t^2-336t^3. \label{eq:rankthree}
\end{align}
The derivative is strictly negative on \([0,1/2]\), and
\(q_{99/200}(R)=-972/15625\). At the endpoint \(q_4(R)=-3/2\), giving
the normalized expectation \(-4/151875\) in \eqref{eq:expectation}.
Every nonzero test of rank at most two has strictly positive expectation
on this interval. At the endpoint this follows from \(p=4/9\), and below it
from the strictly positive right side of \eqref{eq:cube}.
\end{proof}

Equation~\eqref{eq:rankthree} isolates the effect of coherence. All three
diagonal contributions are positive, while the six cross terms together
reverse the sign. The number \(99/200\) is a convenient rational lower
endpoint. We do not determine the earliest onset of NPT for this filter.
Earlier examples of a rank-three obstruction for coordinate filters can be
found in \cite{Trifferent2026,LuCode}. Here the obstruction occurs in the
same code as the strictly positive rank-two bound. Figure~\ref{fig:threshold} compares the two ranks. This physical argument
and the arithmetic examples are outside the Lean development.

\begin{figure}[!ht]
\centering
\begin{minipage}[c]{.605\linewidth}
\centering
\begin{tikzpicture}[x=.76cm,y=.18cm,font=\small]
 \fill[teal!6] (5,-10) rectangle (10,10);
 \foreach \y in {-10,-5,0,5,10}{
   \draw[slate!23,line width=.35pt] (0,\y)--(10,\y);
   \node[anchor=east,text=slate] at (-.10,\y) {\(\y\)};
 }
 \draw[slate!70] (0,-10)--(0,10) (0,0)--(10,0);
 \draw[slate!70,densely dashed] (5,-10)--(5,10);
 \foreach \x/\lab in {0/0.490,2/0.492,5/0.495,8/0.498,10/0.500}{
   \draw[slate!60] (\x,-10)--(\x,-10.35);
   \node[anchor=north,text=slate] at (\x,-10.28) {\(\lab\)};
 }
 \node[anchor=south west,text=ink] at (-.17,10.15) {\(10^3 q_t/N\)};
 \node[anchor=south east,text=teal,font=\footnotesize\sffamily] at (9.94,5.9) {Certified interval};
 \node[anchor=west,text=ink] at (10.72,-11.65) {\(t\)};
 \draw[teal,very thick,dash pattern=on 4pt off 1.6pt]
  plot[domain=0:10,samples=21] (\x,{0.96450617*(1+0.0004*(10-\x))^4});
 \draw[rust,very thick] plot[domain=0:10,samples=41]
  (\x,{-9.25925926+1.77777778*(10-\x)-(10-\x)^2/1800+((10-\x)^3/1000)*0.00207407});
 \fill[rust] (5,-.384) circle[radius=1.65pt] (10,-9.25926) circle[radius=1.65pt];
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.365\linewidth}
\raggedright\small
{\color{teal}\sffamily\bfseries Dashed line\par}
Lower bound for all tests of rank at most two,
\(\frac{5}{5184}((6-2t)/5)^4\), by Proposition~\ref{prop:propagated-margin}.
\par\vspace{7pt}
{\color{rust}\sffamily\bfseries Solid line\par}
Exact rank-three value \(q_t(R)/162\) from \eqref{eq:rankthree}.
The dots mark \(t=99/200\) and \(t=1/2\).
\end{minipage}
\caption{Separation by Schmidt rank for the code~\eqref{eq:interior}. The shaded interval
shows where the theorem guarantees NPT and one-copy undistillability together.
Both curves use the same scale. Multiply \(q_t/N\) by \(9/(9-3t)^4\) for the physical expectation.}
\label{fig:threshold}
\end{figure}

\begin{example}[A second witness at \(p=1/2\)]\label{ex:boundary}
For \(\{j,k,l\}=\{0,1,2\}\) and \(k<l\), set \(S_j=E_{kl}+E_{lk}\)
and \(H_j=E_{kl}-E_{lk}\), where \(E_{kl}=\ket k\bra l\).
The three \(S_j\), three \(H_j\) and three \(D_j\) give an admissible
basis after normalization. Assign \(S_0,D_0,S_1\) to \(01,02,12\),
respectively, and distribute the remaining matrices bijectively.
Using unnormalized prefixes, put
\[
 R_2=\ket{S_0}\bra{2E_{11}+E_{22}}\otimes\proj{01}
     -\ket{D_0}\bra{S_0}\otimes\proj{02}
     +\ket{S_1}\bra{S_1}\otimes\proj{12}.
\]
Its rank is three. For later use define the trace profile by
\(T_k(C)=\sum_{|S|=k}\norm{\Tr_S C}_F^2\), \(0\le k\le4\).
Direct contraction gives
\((T_0,\ldots,T_4)(R_2)=(32,92,56,4,0)\), hence \(q_4(R_2)=-1/2\).
\end{example}

\section{A positive identity on three replicas}\label{sec:method}

The proof uses an isometric factorization and permutation moments as in
\cite[Sections~3.1--3.3]{TomarCopies}.
We use three replicas, two copies of the isometry and one of its partner.
The extra copy of the isometry lets us condition on a label in one replica
while retaining a full isometry in the other. The Schmidt bound then gives
a positive matrix on a single prefix site. We first specify the moments
and their linear relations, then give the positive matrices and the exact
identity that combines them.

\subsection{The isometry and the swap formula}

Let \(Q=\C^2\) and choose an isometry \(A:Q\to\HH\) onto a plane in
\(\mathcal S\) containing \(\im C\). For rank zero or one we complete an
orthonormal basis inside \(\mathcal S\). Set \(B=C^*A\). Since \(AA^*\)
fixes \(\im C\), we have
\begin{equation}\label{eq:factor}
 \begin{gathered}
 C=AB^*,\qquad A^*A=I_2,\qquad \norm{B}_F^2=N,\\
 A_{xyi,\nu}=(M_i)_{xy}w_{i\nu},\qquad
 w_i=(w_{i0},w_{i1})^{\Trps},\qquad
 \sum_{i\in\dd^2}w_iw_i^*=I_2 .
 \end{gathered}
\end{equation}
The last identity is the complex conjugate of the column orthonormality
relation for \(A\). Conversely, with \(A\) as above, any \(81\times2\)
matrix \(B\) gives an admissible \(C\). In the block with row label \(i\)
and column label \(l\) we have
\[
 C_{il}=\ket{M_i}\bra{Z_{il}},\qquad
 (Z_{il})_{xy}=\sum_{\nu=0}^1\overline{w_{i\nu}}B_{xyl,\nu},
 \qquad r_i=\sum_l\norm{Z_{il}}_F^2 .
\]

Vectorize the two matrices without conjugation as
\(a,b\in\HH\otimes Q\). Put \(\psi=a\otimes a\otimes b\) and
\(Y=\proj{\psi}\), numbering the replicas \(0,1,2\). We group their
factors by site, in the order \(1,2,3,4,Q\). Sites \(1,2\) form the
prefix, and sites \(3,4\) carry the label. Write \(F_j\) for the swap
of replicas \(0,2\) at site \(j\), including \(j=Q\).
For any \(S\subseteq\{1,2,3,4\}\),
\begin{equation}\label{eq:swap}
 \norm{\Tr_S C}_F^2
 =\tfrac12\tr\!\left(Y F_Q\prod_{j\in S}F_j\right).
\end{equation}
Indeed, let \(s,t\) index the sites in \(S\) and \(h,k\) the remaining
sites. Expanding the left side gives
\[
 \sum_{s,t,h,k,\mu,\nu}
 A_{sh,\mu} B_{tk,\nu}
 \overline{A_{th,\nu}B_{sk,\mu}} .
\]
This contracts replicas \(0,2\) with the indicated swaps. The unused
replica \(1\) contributes \(\norm a^2=2\) to the trace. Summing
\eqref{eq:swap} over all sixteen subsets gives
\begin{equation}\label{eq:aab}
 q_4(C)=\tfrac12\tr\!\left[Y F_Q\prod_{j=1}^4(I-F_j/2)\right].
\end{equation}
This expression remains linear in \(\proj b\).

\subsection{Permutation and label moments}

At a site of dimension \(d\), the row and column indices \(u,v\) of
a local operator are triples of letters in \(\{0,\ldots,d-1\}\).
At each prefix site and at \(Q\), use the six matrices
\[
 X_\pi[u,v]=\uno\{v=u\circ\pi\},\qquad
 (u\circ\pi)_j=u_{\pi(j)},\qquad \pi\in S_3 .
\]
We order the permutations lexicographically by their images of \(012\).
Write \(e=012\) and \(f=210\).

At each label site we keep the equality pattern of the six letters
in the concatenation \(uv\). To form the pattern, rename the letters
\(0,1,2\) in order of first appearance. We use only pairs for which \(v\)
is a rearrangement of \(u\). In lexicographic order the patterns are
\[
\begin{array}{llllllll}
000000&001001&001010&001100&010001&010010&010100&011011\\
011101&011110&012012&012021&012102&012120&012201&012210 .
\end{array}
\]
Let \(X_s[u,v]\) indicate pattern \(s\). Its number \(n_s\) of nonzero
entries equals \(3\) for \(000000\) and \(6\) otherwise. Let \(J(\pi)\)
be the set of distinct patterns of \(u(u\circ\pi)\) as \(u\) varies.
The matrix implementing \(\pi\) at a label site is
\(\sum_{s\in J(\pi)}X_s\). In particular,
\[
 \begin{aligned}
 J(e)&=\{000000,001001,010010,011011,012012\},\\
 J(f)&=\{000000,001100,010010,011110,012210\}.
 \end{aligned}
\]

Let \(Y_{\rm av}\) be the average of \(Y\) under the eight operations
generated by complex conjugation, exchanging the two prefix sites and
exchanging the two label sites. Each site exchange acts in all replicas.
These operations preserve the hypotheses and \eqref{eq:aab}.
In particular \(Y_{\rm av}\) is real symmetric. For a word
\(w=(\pi,\rho,s,t,\eta)\), define
\begin{equation}\label{eq:x}
 x_w=\frac{\langle X_\pi\otimes X_\rho\otimes X_s\otimes X_t
                    \otimes X_\eta,Y_{\rm av}\rangle_F}{n_s n_t}
 \in\R .
\end{equation}
There are \(6^3\,16^2=55\,296\) words. Only the two label sites
contribute divisors in \eqref{eq:x}. Expanding \eqref{eq:aab} now gives
\begin{equation}\label{eq:objective}
 q_4(C)=\cL(x):=
 \tfrac12\sum_{\pi,\rho,\sigma,\tau\in\{e,f\}}(-1/2)^k
 \sum_{\substack{s\in J(\sigma)\\ t\in J(\tau)}}
 n_s n_t\,x_{\pi,\rho,s,t,f},
\end{equation}
where \(k\) counts the occurrences of \(f\) among the four permutations
in the outer sum.

\subsection{Linear relations}\label{sec:moment-relations}

Let \(\mathcal E\) be the real subspace of moment arrays defined by the
following homogeneous relations. We show that every array
\eqref{eq:x} belongs to \(\mathcal E\).

\paragraph{Symmetries.}
The entries are unchanged on interchanging the two prefix indices or
the two label indices. They also agree under simultaneous transposition
at all five sites, which inverts each permutation and replaces the pattern
of \(uv\) by that of \(vu\), with fresh renaming. These are symmetries
of \(Y_{\rm av}\). In addition, we may swap column positions \(0,1\)
at all five sites together, since the first two factors in \(\psi\)
coincide. On a permutation this exchanges its first two images, and
on a label pattern it exchanges the first two letters of the column triple.
If the labels at column positions \(0,1\) agree in \emph{both} letters,
we may swap just their qubit indices. In fact the two corresponding
qubit factors in the column are components of the same \(\bar w_i\).

\paragraph{Orthogonality.}
Suppose \(y\in\{0,1\}\) and \(\pi(y)=\rho(y)=z\in\{0,1\}\).
If the label at row position \(z\) differs from the label at column
position \(y\), the moment vanishes. The two prefix sums then contract
an \(M_i\) against an \(\overline{M_l}\) with \(i\ne l\). Since
\(\pi,\rho\) are permutations, no other factor uses these two indices.

\paragraph{Alternation.}
The antisymmetrizer on three copies of \(Q\) vanishes. Thus
\begin{equation}\label{eq:alt}
 \sum_{\eta\in S_3}\operatorname{sgn}(\eta)\,x_{\pi,\rho,s,t,\eta}=0
 \qquad\text{for each }(\pi,\rho,s,t).
\end{equation}

\paragraph{Isometry.}
Take \(\pi(0)=\rho(0)=0\) and \(\eta(0)\ne0\).
At each label site fix the two row letters in positions \(1,2\) and
any rearrangement of them in the corresponding columns.
For \(i=(i_3,i_4)\in\dd^2\), insert \(i_j\) in both row and column
position \(0\) at site \(j=3,4\). Call the resulting patterns
\(s_i,t_i\). Let \(\eta'\) exchange the images of \(0\) and
\(\eta^{-1}(0)\) in \(\eta\). Then
\begin{equation}\label{eq:iso}
 \sum_{i\in\dd^2}
 \left(x_{\pi,\rho,s_i,t_i,\eta'}-2x_{\pi,\rho,s_i,t_i,\eta}\right)=0 .
\end{equation}
The prefix contraction of replica \(0\) is \(\norm{M_i}_F^2=1\).
For \(\eta\), summing over \(i\) joins the remaining qubit indices
by \(\sum_i w_iw_i^*=I_2\). For \(\eta'\), they are already joined,
and the same sum gives \(\sum_i\norm{w_i}^2=2\).
The averages in \eqref{eq:x} respect this calculation. Each pattern
average can be taken over the six permutations of the alphabet, since
all realizations have the same multiplicity. For each fixed pair of
renamings, \(i\) still runs over all nine labels. Thus repeated pairs
of patterns in \eqref{eq:iso} retain their multiplicities.

\subsection{Local maps and compressed matrices}\label{sec:blocks}

The certificate uses two families of matrices \(L_\el(x)\).
The first applies a transpose to a whole replica. The second uses a
conditional reduction on a prefix. In both families the name \(\el\)
specifies one operation \(T\) and one real column matrix \(W\) per
site. Appendix~\ref{app:columns} lists the columns.

Write \(\Gamma\) for the local partial transpose on replica \(0\).
Let \(\Tr_0\) trace out that replica at the site in question and let
\(\Pi_{00}(Z)=(\bra0\otimes I)Z(\ket0\otimes I)\) take its \(00\) block.
On the first prefix we also use the operation
\[
 R(Z)=I_3\tr(Z)-2Z\qquad (Z\in\C^{3\times3}),
\]
writing \(R_0\) for its extension by the identity on replicas \(1,2\).
The five operations \(T\), in site order, are
\[
 \begin{array}{c|ccccc}
  &1&2&3&4&Q\\ \hline
  \mathsf{0}&\Gamma&\Gamma&\Gamma&\Gamma&\Gamma\\
  \mathsf{red}&\Gamma\circ R_0&\Tr_0&\Pi_{00}&\Pi_{00}&\Gamma
 \end{array}
\]
Here \(\Pi_{00}\) is applied to the \emph{pattern matrices} in the table
construction. The resulting map on physical inputs sums over labels.

At a prefix site take all six permutations and at \(Q\) take the first
five. For each of these lists form \(H_{ij}=\tr(X_i^{\Trps}X_j)\).
The determinants for the prefix and qubit lists are respectively
\(119\,439\,360\) and \(5\,184\), using
\(H_{ij}=d^{\#\text{ cycles of }i^{-1}j}\).
Define the local tables by
\[
 \begin{aligned}
 B_j&=\sum_i(H^{-1})_{ij}W^{\Trps}T(X_i)W
 &&\text{at a prefix site or }Q,\\
 B_s&=W^{\Trps}T(X_s)W
 &&\text{at a label site}.
 \end{aligned}
\]
At \(Q\) append \(B_{210}=0\), in view of \eqref{eq:alt}. We use
\({}^{\Trps}\) for ordinary transpose.
Restoring site indices on the tables, the compressed matrix is
\begin{equation}\label{eq:block}
 L_\el(x)=\sum_{w=(\pi,\rho,s,t,\eta)} x_w\,
 B^{(1)}_\pi\otimes B^{(2)}_\rho\otimes B^{(3)}_s
 \otimes B^{(4)}_t\otimes B^{(Q)}_\eta .
\end{equation}
For each site define a complex linear map on matrix units by
\begin{equation}\label{eq:local-map}
 \Phi(E_{uv})=\sum_j X_j[u,v]\,B_j/n_j ,
\end{equation}
where \(n_j=1\) for permutation indices. Expanding on matrix units
in \eqref{eq:x} gives
\(L_\el(x)=(\Phi_1\otimes\Phi_2\otimes\Phi_3\otimes\Phi_4
\otimes\Phi_Q)(Y_{\rm av})\).

\subsection{Positivity of the compressed matrices}

For a map \(\Psi\), use the Choi matrix
\[
 J(\Psi)_{(u,i),(v,j)}=\Psi(E_{uv})_{ij}.
\]
If \(J(\Psi)=\sum_h z_hz_h^*\succeq0\), then
\(\Psi(X)=\sum_h V_h X V_h^*\), with
\((V_h)_{iu}=(z_h)_{(u,i)}\), as is seen on the matrix units.
Tensor products of such maps therefore preserve positivity.

\begin{lemma}\label{lem:block-positivity}
For the names in the certificate, \(L_\el(x)\succeq0\) for every
physical moment array \eqref{eq:x}.
\end{lemma}
\begin{proof}
We give the local tests and their implications. The finite checks are
specified below. It suffices to treat a single \(Y\), since every term
of \(Y_{\rm av}\) has the same admissible form.

For type \(\mathsf{0}\), all five maps \(\Phi_j\circ\Gamma\) have
positive semidefinite Choi matrices. The product of the five local
transposes is the transpose on the entire first replica, sending \(Y\) to
\[
 \proj{\bar a}\otimes\proj a\otimes\proj b\succeq0 .
\]
Applying the five tested maps gives the desired output because
\(\Gamma^2=\Id\).

For type \(\mathsf{red}\), the two label maps have positive semidefinite
Choi matrices and vanish on \(E_{uv}\) whenever \(u_0\ne v_0\).
Thus we may remove the off-diagonal label blocks in replica \(0\)
before applying any maps. In replica order this replaces \(Y\) by
\begin{equation}\label{eq:cond}
 \sum_{i\in\dd^2}
 \bigl(\proj{M_i}\otimes\proj i\otimes\proj{w_i}\bigr)
 \otimes\proj a\otimes\proj b .
\end{equation}
For the second prefix, \(\Phi_2(E_{uv})\) vanishes if \(u_0\ne v_0\)
and is independent of the common letter otherwise. Consequently
\(\Phi_2=\widehat\Phi_2\circ\Tr_0\), where
\(\widehat\Phi_2(E_{uv})=\Phi_2(E_{(0,u),(0,v)})\) for pairs \(u,v\).
The remaining Choi tests in this family are for
\[
 \Phi_1\circ R_0^{-1}\circ\Gamma,\qquad
 \widehat\Phi_2,\qquad \Phi_Q\circ\Gamma .
\]
Here \(R^{-1}(Z)=(I_3\tr Z-Z)/2\), as follows by composition in
dimension three.

In each term of \eqref{eq:cond}, tracing out the second prefix of
replica \(0\) leaves \(M_iM_i^*\) on its first prefix. Applying \(R\)
there gives \(I_3-2M_iM_i^*\succeq0\). The transposes on this factor
and on its qubit then give
\[
 (I_3-2M_iM_i^*)^{\Trps}\otimes\proj i\otimes\proj{\bar w_i}
 \otimes\proj a\otimes\proj b\succeq0 .
\]
The tested maps recover the action of the original five \(\Phi_j\).
This is where conditioning matters. The operation \(R\) need not
preserve positivity on arbitrary inputs. In \eqref{eq:cond} it acts
on an isolated reduced state satisfying the Schmidt bound.
\end{proof}

\subsection{The rational certificate}

The data in \ttf{Global/AAB\_DosClases.json} form a list
\(\mathcal I\) of records \((\el,K,D,d)\) with fields
\texttt{nombre}, \texttt{K}, \texttt{D}, \texttt{d}.
Here \(d\) is a positive integer, \(D\) is a symmetric integer matrix
and \(K\) is an integer matrix with as many rows as the order of
\(L_\el\) and as many columns as the order of \(D\).
The row indices of \(K\) follow the lexicographic order in
\eqref{eq:block}, with \(Q\) varying fastest. The linear identity below
holds on all of \(\mathcal E\). We need positivity of the compressed
matrices only on the physical arrays in that subspace.

\begin{lemma}[Exact certificate]\label{lem:certificate}
Every \(D\) in \(\mathcal I\) is positive definite, and
\begin{equation}\label{eq:cert}
 \cL(x)=\sum_{(\el,K,D,d)\in\mathcal I}
 \frac{1}{d}\tr\!\left[D K^{\Trps}L_\el(x)K\right]
 \qquad (x\in\mathcal E).
\end{equation}
\end{lemma}
\begin{proof}
The following finite calculation checks the identity and the local
tests of Lemma~\ref{lem:block-positivity}. All decisions use integers
or rational numbers. Section~\ref{sec:verification} describes the
formal verification.

\begin{enumerate}
\item Join words related by the symmetries of
Section~\ref{sec:moment-relations}. Set a connected component to zero
if it contains a word ruled out by orthogonality. This eliminates
\(16\,596\) words and leaves \(1\,584\) classes.

\item Generate \eqref{eq:alt} and \eqref{eq:iso} on these classes.
For each label site in \eqref{eq:iso} the remaining row pair can be
taken to be \(00\) or \(01\), with every distinct ordering in the
column pair. Integer row elimination gives \(294\) independent
relations, leaving \(1\,290\) free coordinates. Form \(32\cL\)
by \eqref{eq:objective}. Before label multiplicities, each term of
weight \(k\) has integer coefficient \((-1)^k2^{4-k}\).

\item Reconstruct the local tables and evaluate \eqref{eq:local-map}
on all matrix units. The support and trace conditions in the proof
of Lemma~\ref{lem:block-positivity} hold. There are \(20\) distinct
local tests, with Choi matrices of order at most \(81\).
After clearing positive denominators, check symmetry and eliminate
each leading diagonal entry. For a block
\(\left(\begin{smallmatrix}c&z^{\Trps}\\z&H\end{smallmatrix}\right)\)
with \(c>0\), continue with \(cH-zz^{\Trps}\). For \(c=0\) require
\(z=0\) and continue with \(H\). No negative pivot or nonzero row
at a zero pivot occurs. The Schur complement criterion proves
positive semidefiniteness in every case.

\item Check the dimensions, symmetry and denominator of each record.
Fraction-free Bareiss elimination without pivoting gives positive
leading principal minors for each \(D\), so Sylvester's criterion
applies. The largest order is \(25\). Group the \(86\) records of
type \(\mathsf{0}\) and \(40\) of type \(\mathsf{red}\) by their
\(106\) distinct names, summing \(KDK^{\Trps}/d\) for each name.

\item For each word take the trace of each grouped matrix times
the corresponding tensor of five tables in \eqref{eq:block}.
Subtract the resulting coefficients from those of
\eqref{eq:objective}, with a common positive denominator.
Pass to the classes in step~1 and reduce by the pivots in step~2.
All \(1\,290\) residual coefficients are zero. Hence the difference
of the two functionals vanishes on \(\mathcal E\).
\end{enumerate}
\end{proof}

\begin{proof}[Proof of nonnegativity in Theorem~\ref{thm:main}]
The factorization \eqref{eq:factor} gives a physical \(x\in\mathcal E\)
with \(q_4(C)=\cL(x)\). By Lemma~\ref{lem:block-positivity} every
summand of \eqref{eq:cert} is the trace of a positive semidefinite matrix
\[
 d^{-1}D^{1/2}K^{\Trps}L_\el(x)K D^{1/2}.
\]
The conclusion follows by summation. The argument divides by no
label mass or Schmidt coefficient and includes singular prefixes and
the boundary \(\norm{M_i}_{\op}^2=1/2\).
\end{proof}

\section{A quantitative margin and the supports of zeros}
\label{sec:margin}

The same compressions that prove positivity also control two features of
the image plane. One is the extent to which its first two one-site
reductions fail to be projections. The other concerns the occurrence of
three distinct letters at a label site across the three replicas.
We first identify these quantities in the moment coordinates, then use
them to prove \eqref{eq:margin} and restrict the possible zeros.

\subsection{A second choice of multipliers}

Use the factorization \eqref{eq:factor} and write
\[
 \alpha_i=\norm{w_i}^2,\qquad
 \beta_l=\sum_{x,y,\nu}|B_{xyl,\nu}|^2,\qquad
 \sum_i\alpha_i=2,\qquad
 \sum_l\beta_l=\norm B_F^2=N .
\]
The two one-site reductions of \(\proj{M_i}\) are
\(\rho_{i,1}=M_iM_i^*\) and
\(\rho_{i,2}=M_i^{\Trps}\overline{M_i}\). For each ordered pair of labels put
\[
 e_{ij}=1-\sum_{k=1}^2\tr(\rho_{i,k}\rho_{j,k})
       =1-\norm{M_iM_j^*}_F^2-\norm{M_j^*M_i}_F^2 .
\]
Each trace lies in \([1/4,1/2]\). The upper bound follows from
\(\rho_{i,k}\preceq I/2\) and \(\tr\rho_{j,k}=1\). For the lower bound,
the two factors in the following trace are positive semidefinite, so
\[
 0\le \tr\big((I-2\rho_{i,k})(I-2\rho_{j,k})\big)
   =4\tr(\rho_{i,k}\rho_{j,k})-1 .
\]
Thus \(0\le e_{ij}\le 1/2\), including when \(i=j\). For a label
\(i=(i_3,i_4)\), let \(i_h\) denote the letter at site \(h\). Define
two nonnegative scalars
\begin{align*}
 F&=N\sum_{i,j}\alpha_i\alpha_j e_{ij},\\
 G&=\tfrac12\sum_{h=3}^4\sum_{i,j,l}\alpha_i\alpha_j\beta_l
       \uno\{i_h,j_h,l_h\ \text{are pairwise distinct}\}.
\end{align*}
All label sums run over \(\dd^2\).

\begin{lemma}[Refined certificate]\label{lem:refined}
Keep the \(126\) pairs \((\el,K)\) in \eqref{eq:cert} in their original
order. Replacing \(D,d\) by the corresponding \(D',d'\) in
\ttf{Margen/Pesos.json} gives
\begin{equation}
 q_4(C)-\frac{F+G}{768}
 =\sum_{(\el,K,D',d')}\frac{1}{d'}
   \tr\big(D'K^{\Trps}L_\el(x)K\big)\ \ge 0 .
 \label{eq:refined}
\end{equation}
\end{lemma}

\begin{proof}
Number both the permutations and the patterns in Section~\ref{sec:method}
starting at zero, and let \(D_0=\{0,1,5,7,10\}\) index the diagonal
patterns. The additional functionals in \eqref{eq:x} are
\begin{align*}
 F&=\sum_{s,t\in D_0} n_s n_t
       \big(x_{0,0,s,t,0}-2x_{2,0,s,t,0}\big),\\
 G&=\sum_{t\in D_0}6n_t\,x_{0,0,10,t,0}.
\end{align*}
Indeed, summing over diagonal patterns in both suffixes leaves the label
of each replica unchanged. The identity contraction gives \(4N\).
Permutation \(2\), with images \(102\), swaps the two copies of \(a\)
on one prefix site. At fixed labels \(i,j\) it produces the overlap
\(\tr(\rho_{i,k}\rho_{j,k})\) times \(\alpha_i\alpha_j\), while the
\(b\) replica contributes \(N\). The coefficient \(2\) recovers the sum
over prefix sites from their average. Pattern \(10\) is \(012012\).
Its six realizations impose three distinct letters at one suffix site,
and averaging over the two suffix sites gives the factor \(1/2\) in \(G\).

Subtract these two functionals divided by \(768\) from the objective
in \eqref{eq:cert}. The exact check in \ttf{Margen/verificar.py}
verifies positivity of all \(d'\) and of the leading principal minors of every \(D'\), then
reduces the coefficient difference by the same linear relations as in
Section~\ref{sec:method}. The residual is zero both with the pattern
multiplicities above and with a direct enumeration of the \(27^2\)
pairs of suffix triples. The matrices \(D'\) are positive definite,
and the positivity of \(L_\el(x)\) gives the inequality.
The resulting bound is formalized as \ttf{BellII.Estabilidad.margen}.
\end{proof}

\subsection{The spectral bound and the six smallest label masses}

Write \(p_i=\norm{M_i}_{\op}^2\) and
\(\bar p=\tfrac12\sum_i\alpha_i p_i\). For each prefix site \(k\)
the matrices \(H_i=p_iI-\rho_{i,k}\) are positive semidefinite, with
\(\tr H_i=3p_i-1\). Using \(H_i\preceq(\tr H_i)I\) gives
\[
 3p_i p_j-p_i-p_j+\tr(\rho_{i,k}\rho_{j,k})
 =\tr(H_iH_j)\le(3p_i-1)(3p_j-1).
\]
Consequently \(e_{ij}\ge -1+4p_i+4p_j-12p_ip_j\).
Averaging with weights \(\alpha_i\alpha_j/4\) replaces \(p_ip_j\)
by \(\bar p^2\). Equation~\eqref{eq:refined} now yields
\begin{equation}
 q_4(C)\ \ge\
 \frac{(1-2\bar p)(6\bar p-1)}{192}\,N+\frac{G}{768}.
 \label{eq:meanbound}
\end{equation}
Since every \(p_i\) lies in \([1/3,1/2]\) and
\((1-2s)(6s-1)\) decreases on this interval, one may replace
\(\bar p\) by \(p=\max_i p_i\). For ranks below two,
\eqref{eq:meanbound} holds for each isometric completion in the code.

For the second bound let \(J\) be any set of three labels of largest
mass \(r_i\), breaking ties arbitrarily. Completeness of the prefix
basis gives \(\sum_j\rho_{j,k}=3I\) by partial trace of
\(\sum_j\proj{M_j}=I_9\). Hence \(\sum_j e_{ij}=9-3-3=3\).
For fixed \(i\), the weights \(v_j=2e_{ij}\) lie in \([0,1]\) and
sum to six. With \(s=\min_{i\in J}r_i\),
\[
 3s+\sum_{j\notin J}r_j
 =\sum_j\min(r_j,s)
 \le\sum_j\big((1-v_j)s+v_jr_j\big)
 =3s+\sum_j v_jr_j .
\]
By Cauchy--Schwarz,
\[
 r_j=\sum_z\left|\sum_\nu w_{j\nu}\overline{B_{z,\nu}}\right|^2
 \le\alpha_j N,
\]
where \(z\) runs through all \(81\) columns of \(C\).
It follows that \(\sum_{j\notin J}r_j\le 2N\sum_j e_{ij}\alpha_j\).
Averaging over \(i\) with weights \(\alpha_i/2\) gives
\begin{equation}
 \sum_{j\notin J}r_j \ \le\ F\ \le\ 768q_4(C)-G .
 \label{eq:tail}
\end{equation}
Together with \eqref{eq:meanbound}, this proves \eqref{eq:margin}.
In particular, four active labels force strict positivity.
Projecting the output of \(C\) onto the three code generators indexed
by \(J\) preserves the image constraint, cannot increase the rank and
changes \(C\) by at most \(\sqrt{768q_4(C)}\) in Frobenius norm.

\subsection{Rank one and the geometry of near equality}

\begin{proposition}[Sharp rank-one bound]\label{prop:rank-one}
If \(C\) has rank one and its image lies in the code, then
\(q_4(C)\ge N/8\). The constant is optimal over all admissible bases.
\end{proposition}

\begin{proof}
Write \(C=\sqrt N\ket u\bra v\) with unit vectors \(u,v\).
For the local swaps \(S_j\) between two replicas, expanding the
partial traces as in \eqref{eq:swap} gives
\[
 \frac{16q_4(C)}{N}
 =\left\langle u\otimes v,\,
    \prod_{j=1}^4\big(I+(I-S_j)\big)\,u\otimes v\right\rangle .
\]
The \(I-S_j\) commute and are positive semidefinite. The identity
term alone gives \(q_4(C)\ge N/16\) for any rank-one matrix.
In the code, the reduction of \(u\) at prefix site \(k\) is a convex
combination of the \(\rho_{i,k}\), since tracing out the labels removes
all cross terms. Thus it is bounded by \(I/2\). Its overlap with the
corresponding reduction of \(v\) is the expectation of \(S_k\), at
most \(1/2\). Keeping also \(I-S_1\) and \(I-S_2\) gives \(16q_4(C)/N
\ge 1+1/2+1/2\).

For sharpness take \(M_\pm=(E_{01}\pm E_{10})/\sqrt2\) at labels
\(00,11\), respectively, with the real completion in
Section~\ref{sec:parameters}. For
\(C=\ket{M_+,00}\bra{M_-,00}\), each single prefix trace has squared
norm \(1/2\) and the double prefix trace vanishes. Each suffix
projector contributes a factor \(1/2\) to the form. Hence
\(q_4(C)=(1-1/4-1/4)(1/2)^2=1/8\), with \(N=1\).
\end{proof}

Suppose \(N>0\) and set \(\varepsilon=q_4(C)/N\).
For \(k=1,2\), the reduction of the plane projector \(AA^*\) at site
\(k\) is \(R_k=\sum_i\alpha_i\rho_{i,k}\). It satisfies
\(0\preceq R_k\preceq I\) and \(\tr R_k=2\). Expanding the squares gives
\begin{equation}
 \sum_{k=1}^2\tr\big(R_k(I-R_k)\big)=F/N\le 768\varepsilon .
 \label{eq:plane-defect}
\end{equation}
Since \(I-R_k\) is positive semidefinite of trace one, the smallest
eigenvalue \(\lambda_k\) of \(R_k\) obeys
\(\lambda_k\le\tr(R_k(I-R_k))\).
Let \(\Pi_k\) project onto two orthonormal eigenvectors for the two
largest eigenvalues, with any choice in a tie. Then
\[
 \sum_i\alpha_i\tr((I-\Pi_k)\rho_{i,k})=\lambda_k,\qquad
 \norm{R_k-\Pi_k}_1=2\lambda_k .
\]
Here \(\norm{\cdot}_1\) is the trace norm. If the two largest
eigenvalues are \(s_1,s_2\), then both are at most one and
\((1-s_1)+(1-s_2)=\lambda_k\).

At a suffix site \(h=3,4\), put \(a_c=\sum_{i:i_h=c}\alpha_i\)
and \(b_c=\sum_{l:l_h=c}\beta_l\).
The contribution of that site to \(G\) is
\[
 a_0a_1b_2+a_0a_2b_1+a_1a_2b_0\ \ge\ N(\min_c a_c)^2 .
\]
It follows from \eqref{eq:refined} that
\(\min_c a_c\le\sqrt{768\varepsilon}\) at both sites.

\begin{proposition}[Necessary conditions for equality]\label{prop:necessary}
Suppose \(C\ne0\) satisfies the hypotheses of Theorem~\ref{thm:main}
and \(q_4(C)=0\). Then \(C\) has rank two. Its image has two or three active
labels in a rectangle of at most two rows and two columns. At each
prefix site \(k\), all active labels satisfy \(\rho_{i,k}=\Pi_k/2\)
for the same rank-two projection \(\Pi_k\). At any suffix site where
two letters occur, the coimage \(\im C^*\) is also supported on
those two letters.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:rank-one} forces rank two. Hence \(B\) has
independent columns, so \(r_i=\norm{B\overline{w_i}}^2\) is positive
exactly when \(\alpha_i>0\). The rank requires at least two active
labels, and \eqref{eq:tail} allows at most three. By
\eqref{eq:plane-defect}, both \(\lambda_k\) vanish. Each active
\(\rho_{i,k}\) is therefore supported on \(\Pi_k\), and its unit trace
and bound by \(I/2\) give \(\rho_{i,k}=\Pi_k/2\).
At each suffix site some \(a_c\) vanishes. If both other letters
occur, their product times \(b_c\) must vanish as \(G=0\). Thus
\(b_c=0\), which proves the assertion for \(\im C^*=\im B\).
\end{proof}

\subsection{A bound for the minimum on a plane}

The following analytic corollary places the formalized margin in the
setting of Tomar's quantitative conjecture \cite[Sec.~2.2 and
Conjecture~7.1]{TomarEndpoint}. For a two-dimensional subspace \(L\)
let \(P_L\) be its orthogonal projector and write
\[
 m_4(L)=\min\{q_4(C):\norm C_F=1,\ \im C^*\subseteq L\},\qquad
 R_j=\Tr_{\{1,2,3,4\}\setminus\{j\}}P_L .
\]
\begin{corollary}\label{cor:plane}
For every plane \(L\) contained in an admissible code,
\[
 m_4(L)\ge\frac{1}{768}\sum_{k=1}^2\tr(R_k(I-R_k))
 \ge\frac{\lambda_{\min}(R_1)+\lambda_{\min}(R_2)}{768}
 \ge\frac{\min_{1\le j\le4}\lambda_{\min}(R_j)}{384}.
\]
\end{corollary}

\begin{proof}
For each candidate \(C\), apply \eqref{eq:plane-defect} to \(C^*\)
with an isometry onto \(L\), even if \(C\) has rank one.
Partial traces commute with adjoints, so \(q_4(C^*)=q_4(C)\).
The reductions \(R_k\) depend only on \(L\), and each of the first
two trace terms dominates \(\lambda_{\min}(R_k)\). Taking the
minimum gives the claim.
\end{proof}

In dimension three the smallest eigenvalue is the third largest.
For four copies the conjecture asks for the coefficient \(1/16\)
on all planes. Corollary~\ref{cor:plane} gives \(1/384\) on planes
in the code. Its first bound can stay positive even when a suffix
reduction is singular. For instance, take two code generators with a
common suffix letter and maximally entangled qutrit prefixes. Their
span has \(R_1=R_2=2I/3\), giving \(m_4(L)\ge1/576\), while the
reduction at the constant site has rank one.

\section{The zeros for a fixed code}\label{sec:zeros}

By Proposition~\ref{prop:necessary}, equality at the endpoint forces
the range into a product of local two-dimensional spaces.
It remains to determine the possible operators on each such range.
Tomar gives a zero on every plane with these local supports by a spin
flip \cite[Lemmas 2.7(a) and B.2]{TomarEndpoint}.
Yan \cite[Proposition 7.1(b)]{Yan2026} and Lu \cite{LuZeros} describe
the factorization when both sides use two levels per site.
Mishra and Senthilkumar \cite[\S8]{MSSupports} give the polynomial
argument and its extension to unrestricted columns, which they credit
to an audit of their repository. We give the argument in coordinates
to identify the factors allowed by the labels. The classification and
its consequences in this section are analytic.

\subsection{Construction}

Fix an admissible basis. Select a set \(P\) of two or three labels
using at most two letters at each suffix site. For \(i\in P\), require
that the Schmidt probabilities of \(\ket{M_i}\) be
\((1/2,1/2,0)\) and that the two local supports be independent of \(i\).
If a suffix site carries a constant letter \(c\) on \(P\), remove that
site. At most one site can be removed. Write \(T\) for the remaining
sites, including both prefix sites.

Choose orthonormal bases of the two prefix supports. At each variable
suffix site use the two letters occurring in \(P\). Let \(g_i\)
be the code generator \(\ket{M_i}\otimes\ket i\) in these coordinates,
with any constant site omitted. Put
\[
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 J_T=\bigotimes_{j\in T}J,\qquad
 V_P=\operatorname{span}_{\C}\{g_i:i\in P\}.
\]
For independent \(u,v\in V_P\) form
\begin{equation}\label{eq:zero-wedge}
 \mathcal B_T(u,v)=u(J_Tv)^{\Trps}-v(J_Tu)^{\Trps}.
\end{equation}
Here \(\Trps\) is the ordinary transpose. Extend the operator by
zero outside the chosen two-dimensional spaces. At a removed site
insert \(\ket c\bra{\xi}\) with arbitrary \(0\ne\xi\in\C^3\).
Restore the site order and conjugate back to the original local bases.

\begin{theorem}[Classification of the zeros]\label{thm:zeros}
Under the hypotheses of Theorem~\ref{thm:main}, the nonzero matrices
with \(q_4(C)=0\) are exactly those obtained by this construction.
Each has rank two and equal nonzero singular values. For a fixed
admissible basis the zero set, including the origin, is a finite union
of complex linear subspaces of dimension at most three.
\end{theorem}

\begin{proof}
Suppose \(C\ne0\) and \(q_4(C)=0\). Initially choose \(P\) to be
the set of active labels of \(C\). Proposition~\ref{prop:necessary} gives all the
conditions on \(P\) and gives rank two. Local unitary conjugations
preserve the partial trace norms. On each site move the range support
into the first two coordinates, enlarging a one-dimensional support
to a plane when necessary.

\emph{The local equation.}
On \(\mathcal V=\operatorname{Hom}(\C^3,\C^2)\), viewed as matrices
with last row zero, the Riesz representative of the trace is
\(P_0=\operatorname{diag}(1,1,0)\). Hence
\[
 \mathcal P(X)=X-\tfrac12\tr(X)P_0,\qquad
 q_4(C)=\langle C,\mathcal P^{\otimes4}C\rangle_F
       =\norm{\mathcal P^{\otimes4}C}_F^2 .
\]
The first equality for \(q_4\) follows by expansion and the second
uses \(\norm{P_0}_F^2=2\), so that \(\mathcal P\) is an orthogonal
projection. The polynomial map
\[
 X\longmapsto(x,y,0)X(-y,x,z)^{\Trps}
 =X_{01}x^2-X_{10}y^2+(X_{11}-X_{00})xy+X_{02}xz+X_{12}yz
\]
has kernel \(\C P_0\). Its five monomials remain independent under
tensor products with disjoint sets of variables. Thus \(q_4(C)=0\)
is equivalent to
\begin{equation}\label{eq:zero-polynomial}
 \left(\bigotimes_{j=1}^4(x_j,y_j,0)\right) C
 \left(\bigotimes_{j=1}^4(-y_j,x_j,z_j)^{\Trps}\right)\equiv0 .
\end{equation}
The variables \(z_j\) retain Bob's third coordinates.

\emph{Factoring the equation.}
Write \(C=a\mu^{\Trps}+b\nu^{\Trps}\), with both pairs independent.
Denote the contractions on the left by \(f_a,f_b\) and on the right
by \(g_\mu,g_\nu\). Each contraction is injective on the relevant
vector space. Setting \(h=\gcd(f_a,f_b)\), write \(f_a=hU\),
\(f_b=hV\). Equation~\eqref{eq:zero-polynomial} and unique
factorization over \(\C\) give
\[
 Ug_\mu+Vg_\nu=0,\qquad g_\mu=Vk,\qquad g_\nu=-Uk
\]
for a common polynomial \(k\). The four original polynomials have
degree one in each site's variables and are homogeneous in each
group. Every factor is multihomogeneous, since both the lowest and
the highest degree in a group add under multiplication. Consequently
\(h,k\) have degree one on the same set of sites \(I\) and degree
zero elsewhere. The factors \(U,V\) have the complementary degrees.
The polynomials \(h,U,V\) are independent of all \(z_j\). After reordering,
\(a=h_0\otimes u\) and \(b=h_0\otimes v\), with \(h_0\) supported on
the sites in \(I\) and \(u,v\) independent on the remaining sites.

\emph{Which factors can be common?}
For any vector in the code, fixing the suffix label \(i\) gives
either zero or a multiple of \(\ket{M_i}\). If \(I\) contained
exactly one prefix site, a nonzero such slice of \(a\) would factor
across the two prefix sites, contradicting Schmidt rank two. If \(I\)
contained both prefix sites, fix a nonzero prefix slice of \(h_0\)
by choosing its suffix letters. Independence of \(u,v\) requires at
least two different strings on the remaining suffix sites. The same
nonzero prefix slice would then belong to two orthogonal prefix lines.

If \(I\) contained both suffix sites, fixing a nonzero coordinate of
\(h_0\) would place \(u,v\) on a single prefix line. If \(I\) contains
one suffix site, two nonzero coordinates of \(h_0\) would give
proportional prefixes at distinct labels after fixing a nonzero slice
of \(u\). Thus a common factor can occur only at a constant suffix
site. Conversely, the linear form of any constant letter divides both
\(f_a\) and \(f_b\). It follows that \(I\) consists precisely of the
removed site, if any, and its complement is \(T\).

On \(T\), the substitution \((x,y,z)\mapsto(-y,x,z)\) is invertible
and \(J^{\Trps}J=I_2\). The row yielding \(V\) on the right is
\((J_Tv)^{\Trps}\) with zero extension, and similarly for \(U\).
The polynomial \(k\) supplies a scalar or an arbitrary row of length
three on the constant site. This proves necessity, with any nonzero
scalar absorbed into \(u\). Conversely, the two terms in
\eqref{eq:zero-wedge} cancel in \eqref{eq:zero-polynomial} as
\(UV-VU\). The constructed range lies in the code. This also covers
a plane selected from three labels that actually uses only two.

\emph{Singular values and linear subspaces.}
Changing the ordered basis \(u,v\) of a plane multiplies
\(\mathcal B_T\) by the determinant of the basis change. For an
orthonormal pair, the two rows obtained from \(J_T\) are orthonormal
as well. Thus the two nonzero singular values before insertion of
the constant site have common square
\(\norm u^2\norm v^2-|\langle u,v\rangle|^2\). The constant site
multiplies both values by \(\norm{\xi}\). A unitary change of local
coordinates contributes only a phase by
\(WJW^{\Trps}=(\det W)J\) for \(W\in U(2)\).

A pair of labels differing in both letters gives a line. A pair
sharing a letter gives a three-dimensional space through the free
row. For a triple, \eqref{eq:zero-wedge} induces an injective linear
map on \(\bigwedge^2 V_P\), since \(J_T\) is invertible. Every
bivector in dimension three is decomposable. Indeed, after relabeling
so that \(a\ne0\),
\[
 ag_1\wedge g_2+bg_1\wedge g_3+cg_2\wedge g_3
 =\bigl(g_1-(c/a)g_3\bigr)\wedge(ag_2+bg_3).
\]
The image for each triple therefore has dimension three. There are
only finitely many choices of \(P\).
\end{proof}

\subsection{Every zero annihilates the code}

\begin{corollary}\label{cor:annihilate}
Let \(P_{\mathcal S}\) be the orthogonal projection onto the code.
Under the hypotheses of Theorem~\ref{thm:main}, \(q_4(C)=0\) implies
\[
 \im C^*\perp\mathcal S,\qquad CP_{\mathcal S}=0,\qquad
 C^2=0,\qquad \tr C=0.
\]
For \(C\ne0\) this gives \(\dim(\im C+\im C^*)=4\).
\end{corollary}

\begin{proof}
Use the coordinates of Theorem~\ref{thm:zeros}. The active prefix
matrices have the form \(U_i/\sqrt2\) on the common supports, with
\(U_i\) unitary. The spin flip on the two prefix sites preserves
each prefix line because
\(J\overline{U_i}J^{\Trps}=\overline{\det U_i}\,U_i\).
On each variable suffix site it interchanges the two letters up to
sign. There is at least one such site. Consequently the spin-flipped
generator \(J_T\overline{g_i}\), with \(\xi\) inserted at any
constant site, is orthogonal to the original generator by a suffix
letter and to every other code generator by the prefix. These vectors
span a space containing \(\im C^*\) by \eqref{eq:zero-wedge}.
Thus \(CP_{\mathcal S}=0\). Since \(P_{\mathcal S}C=C\), the matrix
is square-zero and has trace zero. The dimension statement follows
from rank two and orthogonality.
\end{proof}

\begin{example}[Three active labels]\label{ex:triple}
At \(00,01,10\), respectively, use \(I_2,E_{01}+E_{10},E_{01}-E_{10}\)
in the upper left block, each divided by \(\sqrt2\).
With \(D=(E_{00}-E_{11})/\sqrt2\), complete the basis by
\((D\pm E_{22})/\sqrt2\) and \((E_{j2}\pm E_{2j})/\sqrt2\) for
\(j=0,1\). These nine matrices are orthonormal and each has squared
operator norm \(1/2\). Taking \(u=g_{00}-g_{01}\) and
\(v=g_{01}-g_{10}\) in \eqref{eq:zero-wedge} gives a zero whose
range uses all three labels.
\end{example}

\section{Independent parameters and persistence of equality}\label{sec:parameters}

Right multiplication preserves the range constraint and cannot
increase the rank. This allows us to vary the four parameters in
\eqref{eq:form} using the endpoint result alone.

\begin{theorem}[Parameter cube and common threshold]\label{thm:cube}
Under the hypotheses of Theorem~\ref{thm:main}, for
\(0\le t_j\le1/2\) one has
\begin{equation}\label{eq:cube}
 q_{\boldsymbol t}(C)\ge N\prod_{j=1}^4(1-2t_j).
\end{equation}
For a common parameter \(t\ge0\), the inequality \(q_{(t,t,t,t)}(C)\ge0\)
holds for all admissible bases and all such \(C\) if and only if
\(t\le1/2\).
\end{theorem}

\begin{proof}
For \(L\subseteq[4]\) let
\[
 Q_L(C)=\sum_{S\subseteq L}(-1/2)^{|S|}\norm{\Tr_S C}_F^2 .
\]
All four physical sites remain present, but only sites in \(L\)
are traced. Thus \(Q_{\varnothing}(C)=N\) and \(Q_{[4]}(C)=q_4(C)\).
For \(j\in L\), let \(E_{ab}^{(j)}\) act as \(\ket a\bra b\)
on site \(j\) and as the identity elsewhere. Then
\[
 \sum_{a,b\in\dd}\norm{\Tr_S(CE_{ab}^{(j)})}_F^2
 =
 \begin{cases}
  3\norm{\Tr_S C}_F^2 & j\notin S,\\
  \norm{\Tr_{S\setminus\{j\}}C}_F^2 & j\in S .
 \end{cases}
\]
In the first case, column block \(a\) moves to position \(b\),
with three choices of \(b\). In the second, tracing site \(j\)
selects block \((b,a)\) after the other traces. Pairing subsets
that differ only at \(j\) gives the removal identity
\begin{equation}\label{eq:remove-site}
 \sum_{a,b\in\dd} Q_L(CE_{ab}^{(j)})
   =\tfrac52 Q_{L\setminus\{j\}}(C).
\end{equation}
Theorem~\ref{thm:main} and descending induction now give
\(Q_L(C)\ge0\) for every \(L\). Affinity in each parameter yields
\begin{equation}\label{eq:vertex-mixture}
 q_{\boldsymbol t}(C)
 =\sum_{L\subseteq[4]}
 \left(\prod_{j\in L}2t_j\right)
 \left(\prod_{j\notin L}(1-2t_j)\right)Q_L(C).
\end{equation}
Keeping the empty-set term proves \eqref{eq:cube}.

For sharpness, assign \(M_\pm=(E_{01}\pm E_{10})/\sqrt2\) to
\(00,11\), respectively. Complete the basis with the analogous
four off-diagonal matrices for the pairs \(02,12\) and the three
diagonal matrices \((2I_3-3E_{jj})/3\), \(j\in\dd\).
These matrices are orthonormal, with squared operator norms \(1/2\)
and \(4/9\) for the off-diagonal and diagonal matrices, respectively.
The rank-two operator
\[
 C_*=\ket{M_+,00}\bra{M_-,00}+\ket{M_-,11}\bra{M_+,11}
\]
has range in this code. In the two-copy form at \(t\), the two
prefix operators have diagonal Gram entries \(1-t\) and cross
entry \(-t\). Indeed, each has trace zero and the two partial traces
of each have squared norm \(1/2\) and coincide with those of its
adjoint. The corresponding suffix entries are \((1-t)^2\) and
\(t^2\). Multiplying these entries gives
\[
 q_{(t,t,t,t)}(C_*)=2\bigl((1-t)^3-t^3\bigr)
              =2(1-2t)(1-t+t^2),
\]
which is negative for every \(t>1/2\).
\end{proof}

Theorem~\ref{thm:cube}, including the example for sharpness, is
formalized in Lean, as detailed in Section~\ref{sec:verification}.
The remaining statements in this section are analytic.

\subsection{Propagation of a uniform margin}

\begin{proposition}\label{prop:propagated-margin}
Let \(L_0\subseteq\mathcal S\) be a plane. Suppose that
\(q_4(X)\ge g\norm X_F^2\) for every \(X\) with \(\im X\subseteq L_0\),
where \(g\ge0\). For any such \(C\) and \(0\le t_j\le1/2\),
\begin{equation}\label{eq:propagated-margin}
 q_{\boldsymbol t}(C)\ge gN\prod_{j=1}^4\frac{6-2t_j}{5}.
\end{equation}
\end{proposition}

\begin{proof}
All \(CE_{ab}^{(j)}\) have range in \(L_0\), and their squared norms
sum to \(3N\). Each removal in \eqref{eq:remove-site} therefore
multiplies the lower bound per unit squared norm by \(6/5\). Thus
\(Q_L(C)\ge (6/5)^{4-|L|}gN\). In \eqref{eq:vertex-mixture}
each site contributes \(2t_j+(1-2t_j)6/5=(6-2t_j)/5\).
\end{proof}

For instance, the spectral bound in \eqref{eq:margin} allows
\(g=(1-2p)(6p-1)/192\) on every plane in the code. This gives
\(g=5/5184\) for \(p=4/9\). The uniformity over a fixed plane is
essential to this argument, since the row masses of \(CE_{ab}^{(j)}\)
can differ from those of \(C\).

\subsection{Which zeros persist?}

\begin{proposition}[Equality in the refined bound]\label{prop:sharp-costs}
Under the hypotheses of Theorem~\ref{thm:main}, for any factorization
used in \eqref{eq:refined},
\[
 q_4(C)=\frac{F+G}{768}\quad\Longleftrightarrow\quad q_4(C)=0.
\]
\end{proposition}

\begin{proof}
The two rational certificates \eqref{eq:cert} and \eqref{eq:refined}
use the same positive semidefinite compressions \(K^{\Trps}L_\el(x)K\).
For each compression \(H\), both multiplier matrices \(D,D'\) are
positive definite, as checked in exact arithmetic. Thus
\(\tr(DH)=0\) and \(\tr(D'H)=0\) are each equivalent to \(H=0\).
Since all summands have positive denominators and nonnegative
numerators, the two sums vanish simultaneously.
\end{proof}

\begin{proposition}\label{prop:persistence}
Suppose \(C\ne0\) satisfies the hypotheses of Theorem~\ref{thm:main}
and \(\boldsymbol t\in[0,1/2]^4\) has at least one entry below \(1/2\).
Then \(q_{\boldsymbol t}(C)=0\) if and only if \(q_4(C)=0\) and
exactly one parameter is below \(1/2\), at a suffix site on which
all active labels of \(C\) have the same letter.
\end{proposition}

\begin{proof}
Set \(A_0=\{j:t_j=1/2\}\). The weight of \(Q_{A_0}\) in
\eqref{eq:vertex-mixture} is strictly positive even if some parameters
vanish. Hence \(q_{\boldsymbol t}(C)=0\) implies \(Q_{A_0}(C)=0\).
For each \(L\), the form \(Q_L\) is positive semidefinite on the
linear space of matrices with range in \(\im C\). Every element of
that space satisfies the rank and code constraints. The zeros of
the restricted form therefore constitute a linear subspace.

If \(Q_L(C)=0\) and \(j\notin L\), \eqref{eq:remove-site} gives
\(Q_{L\cup\{j\}}(CE_{ab}^{(j)})=0\) for every \(a,b\).
Summing the kernel elements with \(a=b\) shows
\(Q_{L\cup\{j\}}(C)=0\). Induction gives vanishing for all
\(L\supseteq A_0\), in particular \(q_4(C)=0\).
For \(j\notin A_0\), use \(L=[4]\setminus\{j\}\) in this argument.
Linearity of the kernel gives
\(q_4(CZ^{(j)})=0\) for every local operator \(Z\).

Suppose the local support \(U_j\) of \(\im C\) at this site has
dimension two. Choose a basis vector \(a\) on this site with
\(C(\ket a\otimes I)\ne0\), putting site \(j\) first, and a unit
vector \(b\perp U_j\). Then \(X=C(\ket a\bra b)^{(j)}\ne0\)
has zero endpoint energy. By Theorem~\ref{thm:zeros} it has rank
two, so \(\im X=\im C\). At every site with two-dimensional range
support, the construction in that theorem places the local support
of \(\im X^*\) inside the same plane. This contradicts the support
\(\C b\) at site \(j\).

Thus every site outside \(A_0\) has one-dimensional range support.
Both prefix supports have dimension two. At a suffix site the
reduction of the range projection is diagonal by orthogonality of
the prefixes, with a positive entry for each letter in use. Hence
one-dimensional support means a constant letter. Since at least
two labels are active, only one suffix site can be constant.

Conversely, at such a constant site Theorem~\ref{thm:zeros}
splits off the factor \(\ket c\bra{\xi}\). Its contribution
\(\norm{\xi}^2-t_j|\langle\xi,c\rangle|^2\) is strictly positive
throughout the interval. Partial traces factor over tensor products,
so the other three sites contribute zero at the endpoint and remain
unchanged when only \(t_j\) decreases.
\end{proof}

\subsection{Stronger interior bounds using the three-copy theorem}

This subsection uses external results. Tomar's three-copy endpoint
theorem in arbitrary finite dimensions
\cite[Theorem 1.2]{TomarCopies} applies also to grouped sites.
Together with Yan's partition identity
\cite[Corollary 4.4]{Yan2026}, it gives, in our convention,
\begin{align}
 q_t(C)\ \ge{}&
 (1-2t)(1-t)^3N+\frac{4t(1+2t^2)}{3}\,q_4(C) \notag\\
 &+\frac{t(1-t)(1-2t)(2-3t)}{3}
 \left(N-\tfrac12|\tr C|^2\right),
 \qquad 0\le t\le\tfrac12 .
 \label{eq:yan-common}
\end{align}
For \(C\ne0\) in Theorem~\ref{thm:main} and \(0<t<1/2\), the first
term alone is a strict lower bound. Indeed,
\(|\tr C|^2\le2N\) by the rank bound. If \(q_4(C)=0\),
Corollary~\ref{cor:annihilate} gives \(\tr C=0\), making the last
term positive. Otherwise the middle term is positive. This also
follows from Yan's interior equality criterion
\cite[Theorem 6.5]{Yan2026}, since the code contains no nonzero fully
product vector. A nonzero slice at a fixed label would then be a
product prefix, contradicting the Schmidt bound.

\begin{corollary}\label{cor:external-cube}
Under the hypotheses of Theorem~\ref{thm:cube}, let
\(T=\max_j t_j\). Then
\[
 q_{\boldsymbol t}(C)\ge
 \frac{1-2T}{1-T}\,N\prod_{j=1}^4(1-t_j).
\]
\end{corollary}

\begin{proof}
For \(T=0\) both sides equal \(N\). Otherwise interpolate at the
vertices of \(\{0,T\}^4\), giving weight \(t_j/T\) to \(T\) at
site \(j\). The all-zero vertex has weight zero. At a vertex with
\(1\le s<4\) nonzero entries, fix the row and column indices on
the other sites. The resulting matrices have rank at most two,
and their squared Frobenius norms sum to \(N\). The vertex value is
the sum of their \(s\)-copy forms at \(T\). The endpoint inequalities
for up to three copies and the grouped bounds of
\cite[Theorem 4.1 and Corollaries 4.2--4.3]{Yan2026} give a lower
bound of \((1-2T)(1-T)^{s-1}N\). For \(s=4\) the same bound follows
from \eqref{eq:yan-common} and Theorem~\ref{thm:main}. Averaging
\((1-T)^s\) over the vertices gives
\(\prod_j(1-t_j/T+(t_j/T)(1-T))=\prod_j(1-t_j)\), as required.
\end{proof}

\section{How the code compares with other endpoint families}\label{sec:examples}

We use two rank-two operators on the code~\eqref{eq:interior}. The first
has two disjoint Schmidt planes and high entanglement within each plane.
The second changes only the choice of partner and separates the normalized
trace profile from a convex set. These are tests of specific hypotheses.
They do not establish priority or exclude other proofs of the inequality.

\subsection{Two planes with nine active labels}

Write \(g_{ab}=\ket{F_{ab}}\otimes\ket{ab}\) for the unnormalized generators
in \eqref{eq:interior}, each of norm three. Define
\[
 W=\begin{pmatrix}3&3&2\\2&3&3\\1&1&1\end{pmatrix},\qquad
 T=\begin{pmatrix}-4&-3&-2\\2&3&4\\-1&0&1\end{pmatrix},\qquad
 u=\sum_{a,b} W_{ab}g_{ab},\qquad v=\sum_{a,b} W_{ab}T_{ab}g_{ab}.
\]
Put \(D=\operatorname{diag}(-1,1,1)\otimes I_{27}\), \(L=\spn(u,v)\) and
\begin{equation}\label{eq:two-planes}
 C=484\,u(Du)^*+47\,v(Dv)^* .
\end{equation}
Orthogonality of the generators gives
\(\langle u,v\rangle=0\), \(\norm u^2=423\) and \(\norm v^2=4356\).
Hence both nonzero singular values equal \(204\,732\).
The four columns \(u,v,Du,Dv\) are independent. Indeed, the nonzero
entries with first letter zero and those with first letter nonzero each
see all nine labels, on which the coordinate ratio \(v/u=T_{ab}\)
is nonconstant. A relation restricted to these two parts separately
forces its four coefficients to vanish. Thus \(\im C=L\),
\(\im C^*=DL\), and \(\dim(L+DL)=4\). All nine labels are active.
This particular matrix has \(27\) nonzero columns. Direct summation gives
\(N=83\,830\,383\,648\) and \(q_4(C)=121\,162\,338\,723/4\).

\begin{proposition}\label{prop:cuts}
Every nonzero vector in either \(L\) or \(DL\) has Schmidt rank at least
eight across every partition of its four sites into two pairs. Its local
rank at every site is three.
\end{proposition}

\begin{proof}
For a pair of sites \(J\), let \(A_J(w)\) be the \(9\times9\) coefficient
matrix with sites in \(J\) as rows and the other sites as columns, each
in lexicographic order. Set \(d_J(z)=\det A_J(v+zu)\). The table gives
the coefficients in ascending order modulo \(101\), followed by the two
ranks over \(\C\).
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrrrcc@{}}
\toprule
Cut & \(1\)& \(z\)& \(z^2\)& \(z^3\)& \(z^4\)& \(z^5\)& \(z^6\)& \(z^7\)& \(z^8\)& \(z^9\)& \(u\)& \(v\)\\
\midrule
\(12\mid34\)&0&15&0&6&0&15&0&15&0&50&9&8\\
\(13\mid24\)&23&51&51&25&21&64&29&95&0&42&9&9\\
\(14\mid23\)&0&21&25&16&65&43&26&51&0&97&9&8\\
\bottomrule
\end{tabular}
\end{center}
For each row, Euclidean division over \(\mathbb F_{101}\) gives
\(\gcd(d_J,d'_J)=1\) and the leading coefficient is nonzero.
The resultant is therefore nonzero over the integers. A complex point of
rank at most seven would make all cofactors vanish, giving
\(d_J=d'_J=0\) there. The point at infinity corresponds to \(u\) and has
rank nine. These conclusions carry over to \(DL\) because \(D\) is local.
If one site had rank at most two, grouping it with another site would give
rank at most six.
\end{proof}

For the subspaces \(V_c\) of \cite[Section 4]{TomarEndpoint}, the spanning
words are a constant string of \(c\)'s and strings with a single \(c\)
replaced by a third letter. Each vector in \(V_c\) is a sum of two
products across any cut, by grouping the possible changes on the two
sides. Hence \(V_0+V_1\) gives rank at most four, even after local basis
changes. Proposition~\ref{prop:cuts} rules out this condition on either
side of \eqref{eq:two-planes}. The local support projections of the two
planes are both \(I_3\) at each site. Their overlap is three, above the
threshold two in \cite[Lemma 6.1]{TomarEndpoint}. The joint dimension
also rules out the common-plane hypothesis of
\cite[Theorem 8.1]{TomarEndpoint}.

Conversely, the projection onto \(\spn(\ket{0000},\ket{1111})\) fits
\cite[Theorems 4.7 and 8.1]{TomarEndpoint}. No admissible code contains
a nonzero fully product vector, as fixing any nonzero label slice of such
a vector would give a rank-one prefix. Thus neither family of range
conditions contains the other.

\subsection{The stabilizer case and its limits}

For the canonical choice
\(M_{ab}=3^{-1/2}\sum_j\omega^{bj}E_{j,j+a}\), where
\(\omega=e^{2\pi\mathrm i/3}\) and \(Z\ket j=\omega^j\ket j\), the two
commuting Pauli checks
\[
 Z_1^{-1}Z_2 Z_3^{-1},\qquad X_1X_2 Z_4
\]
fix every generator. The first phase is \(\omega^{-j+j+a-a}=1\).
The second shift contributes \(\omega^{-b}\), canceled by the fourth
site. The checks are independent and the joint fixed space has dimension
\(81/9=9\), as is also seen by tracing the average of their nine products.
It is exactly the code. The sign for this choice is already covered by
\cite{DexterCodes}.

By contrast, suppose a product unitary acts by a common phase on the plane
\(L\) in \eqref{eq:two-planes}. Each local factor must commute with the
corresponding one-site reduction of \(uv^*\). These reductions are diagonal
with respective diagonals
\[
 (87,0,-87),\qquad (24,-51,27),\qquad
 (-639,639,0),\qquad (-261,0,261).
\]
Their spectra are simple, so each local factor is diagonal. Denote the
four families of phases by \(\alpha_x,\beta_y,\gamma_a,\delta_b\).
Since \(u\) has nonzero coefficients at every allowed position,
\(\alpha_x\beta_{x-f(a,b)}\gamma_a\delta_b\) is constant for all \(x,a,b\).
Taking \(a=0\) makes \(\delta_b\) and \(\alpha_x\beta_x\) constant.
Taking \(a=1\) and comparing \(b=0,1\) gives
\(\beta_{x+1}=\beta_{x-1}\), so all four factors are scalar.
This excludes even one nontrivial product check on \(L\), and hence on
\(DL\), in any local basis.

\subsection{The trace profile with a different partner}

For tests satisfying \(\dim(\im C+\im C^*)\le2\), Lu
\cite[Eq.~(1)]{LuIndependent} obtains \(|T_1-T_3|\le2N\).
Every convex combination of normalized profiles \(T_k/N\) in this class
obeys the same inequality after normalization. On the very same plane
\(L\), take
\begin{equation}\label{eq:partner}
 Y=(3u-v)\bra{2000}-(2u+v)\bra{0012}.
\end{equation}
The two coefficient vectors are independent. Evaluation gives
\[
 (T_0,\ldots,T_4)(Y)=(14\,211,30\,293,21\,349,1\,789,0),\qquad
 q_4(Y)=33\,425/8 .
\]
Here \(T_1-T_3-2N=82>0\). This excludes a reduction by convex mixing
of the full normalized common-plane profiles. The coimage of \(Y\)
itself uses only two computational words, so local support reductions
are still available for \(Y\). Appendix~\ref{app:tests} gives additional
comparisons for \eqref{eq:two-planes}.

\section{Verification, scope and reproducibility}\label{sec:verification}

\subsection{Which statements have formal proofs?}

The formal object is a matrix inequality. In \ttf{BellII.bellII}, the
row and column indices both range over four qutrits, \ttf{EsBase}
specifies Hilbert--Schmidt orthonormality, and the prefix bound uses the
operator on Euclidean space. The range is that of the complex matrix
acting on column vectors. The sixteen subsets are indexed from zero
in the formal source. For each fixed pair of outside indices,
\ttf{trazaExterior} traces the submatrix on the inside indices.
This is the convention of \eqref{eq:form}. The physics of the measurement
and the distillation criterion enter separately in Section~\ref{sec:filter}.

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.17\linewidth}>{\raggedright\arraybackslash}p{.39\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Evidence & Statements & Source or dependency\\
\midrule
Lean 4 & Theorem~\ref{thm:main}, including both bounds, and the refined
inequality~\eqref{eq:refined} &
\ttf{BellII/Teorema.lean} and \ttf{Estabilidad/Teorema.lean}\\[3pt]
Lean 4 & Propositions~\ref{prop:rank-one} and~\ref{prop:necessary},
the near-equality estimates and the real rank-one and rank-two examples &
\ttf{Estabilidad} and \ttf{Complementos}, including \ttf{Ejemplo},
\ttf{RangoUnoOptimo}, \ttf{Actividad} and \ttf{Sufijos}\\[3pt]
Lean 4 & Theorem~\ref{thm:cube}, removal, interpolation and the sharp
universal common threshold &
\ttf{Complementos/Intervalo.lean} and \ttf{Complementos/Extremo.lean}\\
\midrule
Analytic & Corollary~\ref{cor:plane}, Theorem~\ref{thm:zeros},
Corollary~\ref{cor:annihilate} and Proposition~\ref{prop:persistence} &
The margin, polynomial factorization and linearity of restricted kernels\\[3pt]
Analytic & Propositions~\ref{prop:propagated-margin} and~\ref{prop:sharp-costs} &
Removal for the former, strict definiteness checked over the rationals for the latter\\[3pt]
Analytic and computational & Theorem~\ref{thm:filter}, Examples~\ref{ex:boundary} and~\ref{ex:triple},
Section~\ref{sec:examples} and Appendix~\ref{app:tests} &
Distillation criterion, explicit contractions, ranks and determinant polynomials\\[3pt]
External inputs & Equation~\eqref{eq:yan-common} and
Corollary~\ref{cor:external-cube} &
Lower-copy results and grouped forms \cite{TomarCopies,Yan2026}\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{The finite calculation inside Lean}

For each of the two identities, the Lean proof clears positive
denominators and groups the \(126\) records by their \(106\) names.
For each symmetric grouped multiplier \(G_0\) it verifies an upper
triangular \(V\) with positive diagonal such that \(G_0V\) is lower
triangular with nonnegative diagonal. Then \(V^*G_0V\) is Hermitian
and lower triangular, hence diagonal and positive semidefinite.
This proves the sign needed by the formal argument. The separate
strict-definiteness test on the individual \(D,D'\) is used for
Proposition~\ref{prop:sharp-costs}.

Lean checks the local Choi matrices and the constraints used for conditioning.
The sum of real parts over \(6^2\) label renamings and four site exchanges
gives \(144x\). The integer objective is
\(32\cL(144x)=4608q_4(C)\). After subtracting explicit combinations of
the relations, each of the \(16^2\) pairs of patterns leaves \(216\)
integer coefficients \(c_j\). With \(b=2^{144}\), Lean checks
\[
 \sum_{j=0}^{215}c_j b^j=0,\qquad |c_j|<b .
\]
Reduction modulo \(b\) forces \(c_0=0\). Division and repetition force
all the coefficients to vanish. The proof checks the numerical data
against the objective within Lean. It does not rely on the search
software, a floating-point tolerance or acceptance of an external
certificate as an axiom.

\Needspace{8\baselineskip}
\subsection{Reproduction and review status}

The \href{https://github.com/jorgegonzalez02-9/BellII-Lean/tree/6d4ea3ef27d0338a23196ae856ce167c819b2b8a}{Bell II repository}
provides the Lean~4.36.0 proofs, a pinned Mathlib revision and the arithmetic
supplement. The internal checks cover \(118\) modules, \(115\) local kernel
replays and \(65\) axiom inspections. The only reported axioms are
\ttf{propext}, \ttf{Classical.choice} and \ttf{Quot.sound}.
The repository gives instructions for replaying the transitive dependencies
from an empty environment.

In \ttf{arithmetic/}, run \ttf{python3 -B check\_examples.py} and compare
with \ttf{results.txt}. This checks the partial traces and uses a separate
tensor contraction for \eqref{eq:two-planes}, the two rank-three witnesses
and the three-label zero. It also checks the two minors in
Appendix~\ref{app:averaging}. The command \ttf{python3 -B auditar.py}
checks both certificates over the rationals and regenerates \(47\) Lean files
for bytewise comparison with the proof sources.

\paragraph{Scope of review.}
The audits are internal. Independent external review remains pending,
in particular for the physical interpretation, the classification with
unrestricted columns, the examples and the literature comparison.
References to Tomar use the numbered Hexagon versions. The bibliography
identifies the records and source revisions consulted on 21 December 2026.
No general priority claim is made.

\paragraph{Authorship and AI assistance.}
Jorge González de Gracia, an independent researcher, is the sole human author.
He initiated and directed the research project, established its objectives,
guided its development and determined the requirements for mathematical
rigor, formal verification and reproducibility.

The research was conducted with extensive use of OpenAI Codex, including
autonomous mathematical exploration, the development of proof strategies,
analytic deductions, the construction of examples and computational
certificates, Lean~4 formalization, literature analysis, reproducibility
checks and manuscript preparation.

The scope of formal verification is explicitly distinguished from the analytic
results. Independent external scientific review remains pending.

\appendix
\section{Columns of the local compressions}\label{app:columns}

Each name \(\el\) consists of \texttt{0:} or \texttt{red:110:} followed
by five characters in the site order \(1,2,3,4,Q\) of \eqref{eq:block}.
The first string specifies type \(\mathsf{0}\). In the second, the
digits \(110\) specify transposition on replica \(0\) at the remaining
prefix site and at \(Q\), with no transposition on replica \(1\).
The label sites have already been restricted to the \(00\) block of
replica \(0\) in the table construction.

The tables give the columns of \(W\) in order, without normalization.
Here \(e_{ijk}\) denotes a standard basis vector with letters \(i,j,k\)
in replica order \(1,2,0\). Thus its index in the
\(0,1,2\) convention of the moments is \((k,i,j)\). The two-index
vectors \(e_{ij}\) use replica order \(1,2\). Each sum over \(j\) runs
over the alphabet of the local site.

\subsection{Three remaining replica positions}

This table applies at every site for type \(\mathsf{0}\), and at
sites \(1,Q\) for type \(\mathsf{red}\).
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Site & Character & Columns of \(W\)\\
\midrule
Any qutrit & \(+\) & \(e_{012}+e_{102}\)\\
Any qutrit & \(-\) & \(e_{012}-e_{102}\)\\
Prefix or \(Q\) & \(\mathsf d\) &
  \(\sum_j e_{0jj},\ \sum_j e_{j0j}\)\\
Label or \(Q\) & \(0\) & \(e_{001}\)\\
Label & \(\mathsf a\) &
  \(e_{000},\ e_{011}+e_{022},\ e_{101}+e_{202}\)\\
Label & \(\mathsf d\) & \(e_{011}-e_{022},\ e_{101}-e_{202}\)\\
\bottomrule
\end{tabular}
\end{center}

\Needspace{14\baselineskip}
\subsection{Two remaining replica positions}

For type \(\mathsf{red}\), the second prefix has been traced over
replica \(0\), and each label site has been restricted as above.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Site & Character & Columns of \(W\)\\
\midrule
Second prefix & \(+\) & \(e_{00}\)\\
Second prefix & \(-\) & \(e_{01}-e_{10}\)\\
Label & \(0\) & \(e_{00}\)\\
Label & \(1\) & \(e_{11}\)\\
Label & \(\mathsf a\) & \(e_{01},\ e_{10}\)\\
Label & \(+\) & \(e_{12}+e_{21}\)\\
Label & \(-\) & \(e_{12}-e_{21}\)\\
\bottomrule
\end{tabular}
\end{center}
The product of the five column counts gives the order of \(L_\el\).
The proof uses only the compressions appearing in \eqref{eq:cert}
and requires neither orthonormality nor completeness of these columns.

\section{An invariant-subspace proof of block positivity}\label{app:averaging}

We give a second proof of Lemma~\ref{lem:block-positivity} that
explains the inverse Gram matrices in Section~\ref{sec:blocks}.
It uses the fact that averaging unitary conjugations over a compact
group projects orthogonally onto its commutant. Indeed, Haar invariance
makes the average invariant, and the inner product with any invariant
matrix is unchanged by averaging.

\subsection{The local invariant spaces}

Independently at each site, act by the same unitary on all three
replicas. Use the full unitary group at each prefix site and at \(Q\),
and the group of monomial unitaries at each label site. The latter
group consists of diagonal phases and permutations of letters and
their products. Let \(\mathcal P\) denote the average of these
conjugations on the five sites.

At a label site, invariance under the phases forces an entry with
indices \(u,v\) to vanish unless the two triples have the same letter
multiplicities. Invariance under permutations makes the surviving entries
constant on each pattern. Hence the sixteen matrices \(X_s\) form an
orthogonal basis, with squared norms \(n_s\).

At a prefix site or at \(Q\), the invariant space is spanned by the
replica permutations \(X_\pi\). For completeness, here is a direct
dimension check for the two local dimensions. Start with the space
invariant under monomial unitaries. Its dimension is \(10\) for \(d=2\)
and \(16\) for \(d=3\), since for \(d=2\) we omit the six patterns
using three letters. Commutation with the tensor cube of every unitary
implies, by differentiation, commutation with
\[
 J=V\otimes I\otimes I+I\otimes V\otimes I+I\otimes I\otimes V,
 \qquad V=E_{10}-E_{01}.
\]
Form the matrix with columns given by the entries of \(X_sJ-JX_s\)
in lexicographic order of \(uv\). The columns follow the pattern order
of Section~\ref{sec:method}. Number the rows from zero. Each minor
of order \(m\) below uses the first \(m\) columns.
\[
\begin{array}{cclc}
 d & \text{Order} & \text{Rows} & \text{Determinant}\\ \hline
 2 & 5 & 1,2,4,8,16 & -1\\
 3 & 10 & 1,3,9,27,59,61,73,81,167,169 & 1
\end{array}
\]
These minors bound the dimensions of the full invariant spaces by
\(5\) and \(6\), respectively. The permutation matrices commute with
the tensor cubes, and the Gram determinants in Section~\ref{sec:blocks}
give the matching lower bounds. The single dependence at \(Q\) is
the alternating relation \eqref{eq:alt}.

\subsection{Projection and conditioning}

For an independent list \(X_i\) with Gram matrix \(H\), the local
orthogonal projection sends \(Z\) to
\[
 \sum_{i,j}X_i(H^{-1})_{ij}\langle X_j,Z\rangle_F .
\]
At a label site the inverse is diagonal with entries \(1/n_s\).
At \(Q\) one may equally use all six permutations and the Moore--Penrose
inverse of their Gram matrix, since the alternating combination
represents the zero matrix. Taking the tensor product of the local
projections, applying the five operations \(T_j\) from
Section~\ref{sec:blocks}, and compressing by \(W=\bigotimes_j W_j\)
therefore gives
\[
 L_\el(x)=W^{\Trps}
 \bigl(\textstyle\bigotimes_j T_j\bigr)
 \bigl(\mathcal P(Y_{\rm av})\bigr)W .
\]

Each integrand of the average still has the required replica structure.
Prefix unitaries \(U_1,U_2\) act by \(M_i\mapsto U_1M_iU_2^{\Trps}\).
The qubit unitary rotates all \(w_i\) together, and monomial unitaries
on the label sites relabel the terms and introduce phases. These changes
preserve both the Schmidt bound and \eqref{eq:factor} for the transformed
pair. For type \(\mathsf{0}\), the product of the \(T_j\) transposes
one entire replica and hence preserves positivity on every integrand.
For type \(\mathsf{red}\), the two \(00\) blocks select a single label
in replica \(0\) of the transformed integrand. This gives one term of
\eqref{eq:cond}, with that label. Tracing the second prefix, applying
\(R\) to the first, and transposing the remaining factors of replica
\(0\) gives a positive semidefinite matrix by the same conditional
Schmidt bound. Averaging and compression preserve this property, proving
the lemma independently of the Choi tests.

\section{Further tests on the nine-label plane}\label{app:tests}

We record the details behind the additional comparisons for
\eqref{eq:two-planes}. All concern explicit sufficient conditions in
the cited texts. A failed test provides no conclusion about positivity
outside the hypotheses of that test.

\subsection{Coordinate supports}

A triple of distinct words is separated at a site if all three letters
occur there. Coordinate results use, among other conditions, at least
one separating site per triple \cite{Trifferent2026}, or an even number
of separating sites per triple \cite{Singh2026,LuCode}. Neither condition
can hold on a set of words whose span contains \(L\), even after local
unitary changes.

Indeed, the three ranks of \(u\) force every projection of the set onto
two sites to contain all nine pairs. Suppose two distinct words agree
on two sites. They differ in one or two of the other positions. In
the latter case choose a third word by prescribing its two differing
positions. Crossing the two original pairs gives no separation, and
using a fresh letter at one position while repeating a letter at the
other gives exactly one separation. In the former case, prescribe the
letter at the single differing position and change a common position to
ensure a third word. Again one can force either zero or one separation.
Thus either criterion requires each two-site projection to be injective
as well. The resulting nine words would occupy distinct rows and columns
in every balanced flattening, so the three ranks of \(v\) would all equal
its number of occupied words. They are \(8,9,8\). The argument also applies
to \(DL\).

\subsection{One-site marginals}

For every nonzero \(w=\lambda u+\mu v\), the probability of observing
letter \(2\) at site three is
\[
 \frac{27|\lambda|^2+18|\mu|^2}{423|\lambda|^2+4356|\mu|^2}\le\frac3{47}.
\]
An absolutely maximally entangled vector has probability \(1/3\).
For unit vectors at distance \(\epsilon\), the probabilities of an event
differ by at most \(2\epsilon\). If two plane projections are at operator
distance \(\delta<1\), projecting and normalizing a unit vector in the
first plane moves it by at most \(2\delta\). Consequently the gap
\(1/3-3/47\) excludes, in particular, the radii \(1/19200\) and \(1/96000\)
in the corresponding results of \cite{Xiong2026}. A change of local
basis transports the test projection along with the plane.

The nine blocks of \(C\) obtained by fixing one row letter and one
column letter are independent at each site. Thus the local matrix
space in \cite[Eq.~(2)]{LuIndependent} is all of \(M_3(\C)\), and
the squared projection norm of \(I_3\) equals three. For the other
marginal test of \cite{LuIndependent}, write \(w_{j,a}=(\bra a_j\otimes I)w\)
with site \(j\) moved first. Use \(u_{1,0},v_{2,2},v_{3,0},v_{4,0}\)
as trial vectors in the four Rayleigh quotients of \(\Tr_j P_L\).
Their sum is \(4760412186567781/2186214940629720>2.17\), so
\(\sum_j\norm{\Tr_j P_L}_{\op}>2\).

For the lifted marginal condition of \cite{DexterMarginalsAndPlanes},
purify \(P_L/2\) as
\((u\otimes\ket0/\sqrt{423}+v\otimes\ket1/\sqrt{4356})/\sqrt2\).
Let \(\rho_{jQ}\) be the reduced state on site \(j\) and the auxiliary
qubit, extended by identities when summed. Compressing
\(I-\sum_j\rho_{jQ}\) at word \(0212\) and taking a congruence by
\(\operatorname{diag}(\sqrt{846},\sqrt{8712})\) gives
\[
 \begin{pmatrix}846&0\\0&8712\end{pmatrix}
 -\begin{pmatrix}640&1014\\1014&6956\end{pmatrix}.
\]
Its determinant is \(-666\,460\), so the required positivity fails.

\subsection{A collective qutrit factor}

In the collective decomposition of \cite{DexterCollectiveProduct}, the
operators \(X^{\otimes4},Z^{\otimes4}\) act as a Weyl pair on a logical
qutrit and trivially on the remaining factor. Suppose a plane lies in
\(\C^3\otimes x\) for one fixed unit vector \(x\) of that remaining factor.
A nonidentity single-site Weyl \(X^aZ^b\) has a nontrivial character under
conjugation by the collective pair. Taking its matrix element at \(x\)
on the remaining factor gives a scalar multiple of a traceless logical
Weyl, since each character space in \(M_3(\C)\) is one-dimensional.

The compression \(B\) of a traceless unitary to a plane in \(\C^3\)
has singular values \(1,|\tr B|\). In a basis ending with the complementary
unit vector, the bottom-right entry is \(-\tr B\), and the top-left
block of the unitarity equation gives these singular values. Thus
\(\norm B_F^2-2|\tr B|^2\ge0\), including after scalar multiplication.

Sum this difference over the eight nonidentity Weyls at site two,
compressed to \(L\). The sum is invariant under local basis changes
by Parseval's identity on the traceless matrices. Let \(E_a\) be the
Gram matrix of \(u_{2,a}/\sqrt{423},v_{2,a}/\sqrt{4356}\).
Slices for distinct \(a\)'s are mutually orthogonal, so the shifted
Weyls have zero compression. Summing the diagonal Weyls and removing the
identity gives
\[
 6+3\sum_a\tr(E_a^2)-6\sum_a(\tr E_a)^2
    =-\frac{137948947}{776207256}.
\]
This excludes the stated product form on either plane. These calculations
leave open other sufficient conditions, including neighborhoods whose
radii are unspecified.

\printbibliography[heading=bibintoc]
\end{document}